\documentclass[11pt,a4paper]{article}
\usepackage{amsmath,amsfonts,indentfirst,tikz}
\usetikzlibrary{arrows.meta,decorations.markings}
\usepackage[bookmarksnumbered,bookmarksopen,bookmarksopenlevel=1,
 colorlinks,linkcolor=blue!50!black,citecolor=blue!50!black]{hyperref}
\usepackage{bookmark}
\allowdisplaybreaks
\newtheorem{theo}{Theorem}[section]
\newtheorem{conj}[theo]{Conjecture}
\newtheorem{coro}[theo]{Corollary}
\newtheorem{lem}[theo]{Lemma}
\def\qed{\hfill \rule{4pt}{7pt}}
\def\pf{\noindent {\it Proof.} }
\DeclareMathOperator{\mac}{mac}

\begin{document}

\title{Maximum weighted cuts in triangle-free graphs}
\author{Qing Cui\footnote{E-mail:
cui@nuaa.edu.cn.}\\
\\
School of Mathematics\\
Nanjing University of Aeronautics and Astronautics\\
Nanjing 210016, P.R. China}
\date{}

\maketitle

\pdfbookmark[1]{Abstract}{abstract}

\begin{abstract}
For a graph $G$ with nonnegative edge weights, let $\mac(G)$ and $w(G)$ denote the maximum
weight of a cut in $G$ and the total edge weight of $G$, respectively.
Gutin and Yeo [SIAM J. Discrete Math. 37 (2023) 1142--1161] proved that
$\mac(G)\geq 8w(G)/11$ for every triangle-free subcubic graph $G$ and
conjectured the stronger bound $\mac(G)\geq 4w(G)/5$.
In this paper, we prove this conjecture and show that the bound is sharp.
Our result also implies another conjecture of Gutin and Yeo that every
triangle-free subcubic graph has a set of edges meeting each $5$-cycle
in exactly one edge.
For every connected triangle-free graph $G$ and every spanning tree $T$ of $G$,
Gutin and Yeo proved that $\mac(G)\geq w(G)/2+w(T)/4$ and conjectured that
the coefficient of $w(T)$ could be increased from $1/4$ to $3/8$.
We disprove this conjecture by giving a deterministic construction of an
infinite family of weighted triangle-free graphs showing that $1/4$ is
best possible in general.
For triangle-free subcubic graphs, however, our main result yields the conjectured bound
with the optimal coefficient $3/8$.
\end{abstract}



\newpage

\section{Introduction}

All graphs considered here are finite, undirected and simple.
For a graph $G$, let $V(G)$, $E(G)$ and $\Delta(G)$ denote its vertex set, edge set and maximum degree, respectively.
Write $N_G(v)$ for the neighbors of $v$ and $d_G(v)=|N_G(v)|$ for its degree. The order of $G$ is $|V(G)|$.
For $X\subseteq V(G)$, let $G[X]$ be the subgraph of $G$ induced by $X$.
We denote by $C_k$ a cycle of length $k$. A graph is {\it triangle-free} if it contains no $C_3$,
and is {\it subcubic} if $\Delta(G)\leq3$. A vertex of degree three is {\it cubic}; a graph is cubic if all its vertices are cubic.
The {\it odd girth} of a graph is the length of a shortest odd cycle and is taken to be infinity if the graph is bipartite.
An edge whose deletion increases the number of components is a {\it bridge};
a graph with no bridge is {\it bridgeless}.

Let $G$ be an edge-weighted graph with weight function $w:E(G)\to\mathbb R_{\geq0}$.
For $e\in E(G)$, write $w_e=w(e)$. For $F\subseteq E(G)$, put $w(F)=\sum_{e\in F}w_e$.
For every subgraph $H$ of $G$, write $w(H)=w(E(H))$. Thus $w(G)$ is the total edge weight of $G$.
For $X\subseteq V(G)$, the {\it cut} $\delta_G(X)$ consists of the edges with one end in $X$ and the other in $V(G)\setminus X$.
We also refer to the corresponding partition as a cut; either part may be empty.
Write $\delta(v)=\delta_G(\{v\})$ when $G$ is clear.
The maximum weight of a cut in $G$ is denoted by $\mac(G)$.
Since the weights are nonnegative, $\mac(G)$ is also the maximum weight of a bipartite subgraph of $G$.
When $w_e=1$ for every $e\in E(G)$, we call $G$ unweighted.

Our main result extends a classical bound on the size of a maximum cut to graphs with nonnegative edge weights.
Hopkins and Staton~\cite{HS82}
proved that every triangle-free cubic graph has a bipartite subgraph containing at least four fifths of its edges.
Bondy and Locke~\cite{BL86} extended this result to subcubic graphs.

\begin{theo}{\rm(Bondy and Locke~\cite{BL86})}\label{theo1.1}
Every unweighted triangle-free subcubic graph $G$ satisfies $\mac(G)\geq4|E(G)|/5$.
\end{theo}

Bondy and Locke~\cite{BL86} also showed that the Petersen graph and the dodecahedron are the only
connected cubic graphs attaining equality in Theorem~\ref{theo1.1}.
Xu and Yu~\cite{XY08} characterized the seven connected triangle-free subcubic graphs with at least one edge
for which equality holds. For $2$-connected triangle-free subcubic graphs other than these seven graphs,
Zhu~\cite{Zh09} improved the lower bound to $17|E(G)|/21$.

Replacing an edge of integer weight $k$ by $k$ parallel edges need not preserve the degree bound.
Thus Theorem~\ref{theo1.1} does not immediately give its weighted analogue.
Gutin and Yeo obtained the following lower bound for arbitrary nonnegative edge weights.

\begin{theo}{\rm(Gutin and Yeo~\cite{GY23})}\label{theo1.2}
Every triangle-free subcubic graph $G$ satisfies $\mac(G)\geq8w(G)/11$.
\end{theo}

They conjectured that the bound in Theorem~\ref{theo1.1} extends to the weighted case.

\begin{conj}{\rm(Gutin and Yeo~\cite{GY23})}\label{conj1.3}
Every triangle-free subcubic graph $G$ satisfies $\mac(G)\geq4w(G)/5$.
\end{conj}

Recently, Hausmann~\cite{Ha26b} improved the bound in Theorem~\ref{theo1.2} to $15w(G)/19$.
For subcubic graphs of odd girth at least seven and at least nine, he obtained the bounds
$47w(G)/59$ and $4w(G)/5$, respectively.
Our main theorem confirms Conjecture~\ref{conj1.3}.

\bookmark[level=2,dest=theo.1.4]{Theorem 1.4: The four-fifths bound}
\begin{theo}\label{theo1.4}
Let $G$ be a triangle-free subcubic graph with nonnegative edge weights. Then
\begin{align*}
 \mac(G)\geq\frac45w(G).
\end{align*}
The bound is sharp.
\end{theo}

Note that equality holds for the unweighted $C_5$. Theorem~\ref{theo1.4} also settles another conjecture
of Gutin and Yeo~\cite{GY23}: every triangle-free subcubic graph has a set of edges meeting
each $5$-cycle in exactly one edge. This follows by weighting each edge by the number of
$5$-cycles containing it (see \hyperlink{section.8}{Section~8}).

Our second main result concerns how much the weight of a spanning tree can improve the
elementary bound $\mac(G)\geq w(G)/2$. Indeed, each edge lies in exactly half
of the cuts obtained by taking all subsets of $V(G)$.
For connected graphs, Poljak and Turz\'{\i}k~\cite{PT86} proved that
$\mac(G)\geq w(G)/2+w(T_{\min})/4$, where $T_{\min}$ is a minimum-weight spanning tree of $G$.
For triangle-free graphs, Gutin and Yeo~\cite{GY23} obtained two bounds that do not require the
spanning tree to have minimum weight. The first applies to a {\it DFS tree}, that is, a spanning
tree obtained by depth-first search.

\begin{theo}{\rm(Gutin and Yeo~\cite{GY23})}\label{theo1.5}
Let $D$ be a DFS tree of a connected triangle-free graph $G$. Then
\begin{align*}
 \mac(G)\geq\frac{w(G)}2+\frac{3w(D)}8.
\end{align*}
\end{theo}

For an arbitrary spanning tree, they obtained a smaller coefficient.

\begin{theo}{\rm(Gutin and Yeo~\cite{GY23})}\label{theo1.6}
Let $T$ be a spanning tree of a connected triangle-free graph $G$. Then
\begin{align*}
 \mac(G)\geq\frac{w(G)}2+\frac{w(T)}4.
\end{align*}
\end{theo}

Let $\theta$ be the largest constant such that $\mac(G)\geq w(G)/2+\theta w(T)$
for every connected triangle-free graph $G$ and every spanning tree $T$ of $G$.
Theorem~\ref{theo1.6} gives $\theta\geq1/4$, while the unweighted $C_5$ gives $\theta\leq3/8$.
Gutin and Yeo asked for the value of $\theta$. They conjectured that the coefficient of $w(T)$
in Theorem~\ref{theo1.6} could be increased to $3/8$, as for DFS trees in Theorem~\ref{theo1.5}.

\begin{conj}{\rm(Gutin and Yeo~\cite{GY23})}\label{conj1.7}
Let $T$ be a spanning tree of a connected triangle-free graph $G$. Then
\begin{align*}
 \mac(G)\geq\frac{w(G)}2+\frac{3w(T)}8.
\end{align*}
\end{conj}

For subcubic graphs, Theorem~\ref{theo1.4} yields the bound in Conjecture~\ref{conj1.7}.
Indeed, the bipartition of $T$ gives a cut of weight at least $w(T)$. Combining this
bound with $\mac(G)\geq4w(G)/5$ gives the optimal coefficient $3/8$ (see Corollary~\ref{coro9.2}).

Without the degree restriction, however, the coefficient $1/4$ in Theorem~\ref{theo1.6}
is best possible. We disprove Conjecture~\ref{conj1.7} by giving a deterministic construction
of an infinite family of counterexamples over finite fields of characteristic two.

\bookmark[level=2,dest=theo.1.8]{Theorem 1.8: Sharpness of the spanning tree bound}
\begin{theo}\label{theo1.8}
There is an infinite family of connected triangle-free graphs $G_j$, $j\geq1$, with positive
integer edge weights and unique maximum-weight spanning trees $T_j$ such that
\begin{align*}
 \mac(G_j)<\frac{w(G_j)}2+\frac{3w(T_j)}8
 \qquad\text{and}\qquad
 \lim_{j\to\infty}\frac{\mac(G_j)-w(G_j)/2}{w(T_j)}=\frac14.
\end{align*}
Consequently, $\theta=1/4$.
\end{theo}

Both main results allow the two parts of a cut to have arbitrary sizes.
A cut whose parts differ in size by at most one is called a {\it bisection}.
Gerke et al.~\cite{GGYZ24} proved that every subcubic graph has a bisection of weight at least $2w(G)/3$.
More generally, for odd $k\geq1$ and $\Delta(G)\leq k$, they obtained the sharp bound
$(k+1)w(G)/(2k)$ in~\cite{GGYZ26b}.
The unweighted star $K_{1,3}$ shows that the bound for $k=3$ is sharp even for triangle-free graphs.
Excluding $K_{1,3}$, Gerke et al.~\cite{GGYZ26a} obtained $613w(G)/855$ for triangle-free subcubic graphs
and $11w(G)/15$ for bridgeless triangle-free cubic graphs. Wu and Zeng~\cite{WZ26} extended the latter bound
to all triangle-free subcubic graphs other than $K_{1,3}$.
For triangle-free subcubic graphs of order $n$, Hausmann~\cite{Ha26a} obtained the asymptotic bound
$(15/19-c/n)w(G)$ for an absolute constant $c$.

We outline the proof of Theorem~\ref{theo1.4}. In an extremal counterexample
$G$, assign opposite signs to the ends of each edge. Each vertex chooses a majority
sign, breaking ties arbitrarily, and rejects any sign that differs from its
choice. We charge $w_e$ for each rejection on $e$. Since every edge missed
by the resulting cut is charged exactly once, a total charge of at most
$w(G)/5$ suffices.

We assign nonnegative integer weights to pairs of incident edges, called
{\it turns}, so that at each end of $e$ the turns containing $e$ have total
weight $w_e$. Since $G$ is subcubic, at most one sign is rejected at each
vertex. Thus the charge equals the total weight of turns whose signs disagree.
Reversing the signs on either edge alone makes them agree, but reversing
both edges does not. We group the profitable reversals by the endpoint carrying the positive sign.
By Theorem~\ref{theo2.1}, we can choose an independent set of vertices whose
groups account for at least $4/11$ of the total gain. Reversing these groups
simultaneously preserves at least this much gain.

We choose the initial signs by a local majority rule on the signed turn
graph. Averaging the resulting bound in Lemma~\ref{lem3.2} over the input
signs and dividing each turn's contribution between its two edges reduces
the proof to one inequality per edge. For edges of turn degree four, the
equal sums at the two ends allow us to pair units of weight across the ends
and verify the inequality on blocks of two or four units.

The rest of the paper is organized as follows.
In \hyperlink{section.2}{Section~2}, we study the maximum cuts of an extremal
counterexample. In \hyperlink{section.3}{Section~3}, we introduce the signed
turn graph and estimate the gain from reversing signs. We choose the initial
signs in \hyperlink{section.4}{Section~4} and prove the local inequality for
edges of turn degree less than four in \hyperlink{section.5}{Section~5}.
For the remaining edges, we form the blocks in \hyperlink{section.6}{Section~6}
and bound the contributions of their two ends separately in \hyperlink{section.7}{Section~7}.
In \hyperlink{section.8}{Section~8}, we complete the proof of
Theorem~\ref{theo1.4} and apply it to $5$-cycles. In
\hyperlink{section.9}{Section~9}, we prove Conjecture~\ref{conj1.7} for
subcubic graphs and then prove Theorem~\ref{theo1.8}.

\section{The structure of a counterexample}

In this section, we choose an extremal counterexample to Theorem~\ref{theo1.4}.
We use its maximum cuts to restrict the edges at each vertex and on each $5$-cycle.

For a positive rational number $r$, a graph has {\it fractional chromatic number}
at most $r$ if there is a nonempty finite list of independent sets, with
repetitions allowed, in which each vertex belongs to at least a $1/r$ fraction
of the sets. Dvo\v{r}\'ak, Sereni and Volec~\cite{DSV14} proved that every
triangle-free subcubic graph has fractional chromatic number at most $14/5$.
We use the following strengthening of their result.

\begin{theo}{\rm(Dvo\v{r}\'ak, Lidick\'y and Postle~\cite{DLP25})}\label{theo2.1}
If a triangle-free subcubic graph $G$ has no component isomorphic to either of the
graphs $F_{14}^{(1)}$ and $F_{14}^{(2)}$ in Figure~\ref{fig1},
then its fractional chromatic number is at most $11/4$.
\end{theo}

\begin{lem}\label{lem2.2}
If $G$ is isomorphic to $F_{14}^{(1)}$ or $F_{14}^{(2)}$, then $\mac(G)\geq4w(G)/5$.
\end{lem}

\begin{figure}[htb]
\centering
\begin{tikzpicture}[
 vertex/.style={circle,draw,fill=white,minimum size=4.5mm,inner sep=0pt,
                font=\scriptsize},
 cycle edge/.style={line width=0.8pt},
 matching edge/.style={dashed,line width=0.65pt}]
 \foreach \i/\v in {0/1,1/2,2/3,3/7,4/6,5/12,6/11}
  \coordinate (a\v) at ({90-360*\i/7}:1.85);
 \foreach \i/\v in {0/0,1/9,2/4,3/8,4/5,5/13,6/10}
  \coordinate (a\v) at ({90-360*\i/7}:0.95);
 \foreach \i [evaluate=\i as \j using {int(mod(\i+1,14))}] in {0,...,13}
  \draw[cycle edge] (a\i)--(a\j);
 \foreach \u/\v in {0/4,1/11,2/9,3/7,5/10,6/12,8/13}
  \draw[matching edge] (a\u)--(a\v);
 \foreach \i in {0,...,13} \node[vertex] at (a\i) {\i};
 \node at (0,-2.63) {(a) $F_{14}^{(1)}=C+M$};
 \begin{scope}[xshift=7cm]
  \coordinate (b3) at (-0.85,1.7);
  \coordinate (b2) at (0.85,1.7);
  \coordinate (b1) at (1.7,0.85);
  \coordinate (b11) at (1.7,-0.85);
  \coordinate (b12) at (0.85,-1.7);
  \coordinate (b13) at (-0.85,-1.7);
  \coordinate (b8) at (-1.7,-0.85);
  \coordinate (b7) at (-1.7,0.85);
  \coordinate (b4) at (-0.55,0.85);
  \coordinate (b9) at (0.55,0.85);
  \coordinate (b5) at (-0.55,0);
  \coordinate (b10) at (0.55,0);
  \coordinate (b6) at (-0.55,-0.85);
  \coordinate (b0) at (0.55,-0.85);
  \draw[cycle edge] (b0)--(b1)--(b2)--(b3)--(b4)--(b5)--(b8)--(b7)
   --(b6)--(b9)--(b10)--(b11)--(b12)--(b13)--cycle;
  \foreach \u/\v in {0/4,1/11,2/9,3/7,5/10,6/12,8/13}
   \draw[matching edge] (b\u)--(b\v);
  \foreach \i in {0,...,13} \node[vertex] at (b\i) {\i};
  \node at (0,-2.63) {(b) $F_{14}^{(2)}=C'+M$};
 \end{scope}
\end{tikzpicture}
\caption{The two exceptional graphs $F_{14}^{(1)}$ and $F_{14}^{(2)}$, labeled as in Lemma~\ref{lem2.2}.
Solid edges form the cycles $C$ and $C'$, respectively, and dashed edges form the same perfect matching $M$.}
\label{fig1}
\end{figure}

\pf As in Figure~\ref{fig1}, write the two graphs as $C+M$ and $C'+M$,
where $+$ denotes edge union, $C=(0,1,\ldots,13,0)$, and $C'$ is obtained by
reversing the segment $6,7,8$ in $C$. Both graphs have the same perfect matching
\begin{align*}
 M=\{(0,4),(1,11),(2,9),(3,7),(5,10),(6,12),(8,13)\}.
\end{align*}
Assign the following subsets of $\{1,\ldots,5\}$ to the vertices of $C+M$
in order from $0$ to $13$, writing $1245$ for $\{1,2,4,5\}$, and similarly for the others:
\begin{align*}
 \emptyset,\ 1245,\ 23,\ 45,\ 1234,\ 15,\ 2345,\ 12,\ 34,\ 15,\ 24,\ 35,\ 14,\ 1235.
\end{align*}
For each $j\in\{1,\ldots,5\}$, the $j$th coordinate of a label records
whether it contains $j$. The labels at the ends of each edge agree in
exactly one coordinate. Starting with $(0,1)$, these coordinates along $C$ are
\begin{align*}
 3,2,1,4,1,5,2,5,2,3,1,2,1,4
\end{align*}
and those on $M$, in the displayed order, are $5,5,4,3,3,4,3$.

Passing from $C$ to $C'$ replaces $(5,6),(8,9)$ by $(5,8),(6,9)$.
Since vertices $5$ and $9$ have the same label $\{1,5\}$, the assertion holds for $C'+M$ as well.
For each coordinate, take the cut defined by the vertices whose labels contain it.
The five cuts cover every edge four times, so their average weight is $4w(G)/5$. \qed

\bigskip

Call an edge {\it good} if it belongs to the cut under consideration and {\it bad} otherwise.
Reversing a set of vertices means moving each of its vertices to the other part.
We want to force bad edges in a prescribed set, even though we cannot prescribe
a maximum cut. For instance, on a $5$-cycle we shall need a maximum cut missing
at least three edges. The first property below gives this by parity, while the second
lets us compare the cuts missing two specified edges.

\begin{lem}\label{lem2.3}
If Theorem~\ref{theo1.4} fails, then there is a connected counterexample $G$ with
positive even integer edge weights satisfying the following conditions.
\begin{itemize}
\item[(i)] For every nonempty $B\subseteq E(G)$, some maximum cut misses more than $|B|/5$ edges of $B$.
\item[(ii)] For distinct $h,f\in E(G)$, if every maximum cut missing $h$ also misses $f$, then every maximum cut missing $f$ also misses $h$.
\end{itemize}
\end{lem}

\pf We may restrict attention to integer weights. Indeed, if $5\mac(G)<4w(G)$, take
an integer $L$ with $L(4w(G)-5\mac(G))>4|E(G)|$. Replacing $w_e$ by
$\lfloor Lw_e\rfloor$ loses less than $|E(G)|$ in total weight from $Lw(G)$,
and no cut weighs more than $L\mac(G)$.

Choose such a counterexample minimizing $|V(G)|+|E(G)|$. It is connected
because maximum cut weights add over components. On this fixed graph
consider all nonzero nonnegative integer weightings. We claim that the
ratio $\mac(G)/w(G)$ attains its minimum.

Otherwise, the minimum over weightings of total weight at most $N$
drops for infinitely many integers $N$. At each drop, choose a minimizing
weighting; its total weight is $N$. Pass to an infinite subsequence with
the same maximum cut $C$ and with every edge weight and every gap
$w(C)-w(D)$ nondecreasing, where $D$ ranges over all cuts. This is possible
since every sequence of nonnegative integers has an infinite nondecreasing
subsequence and there are finitely many coordinates.

For any two successive weightings $w_1,w_2$ in this subsequence, $w_2-w_1$
is nonnegative and $C$ is maximum for it by the gap inequalities. Thus
the ratio for $w_2$ is a weighted average of the ratios for $w_1$ and
$w_2-w_1$. Both have smaller positive total weight, contradicting the
strict drop at $w_2(G)$.

Among the minimizers choose one with the fewest maximum cuts. It is
still a counterexample, so no edge has weight zero: otherwise we could
delete it. Scale all weights by $2(|E(G)|+2)$ and put $m=\mac(G)$ and
$W=w(G)$. This preserves the ratio and the maximum cuts while making
all weights even. Every positive gap is now at least $2(|E(G)|+2)$.
Neither change below can close such a gap, since it changes the gap by
at most $|E(G)|$ in (i) and by at most two in (ii).

If (i) fails for $B$, delete one unit of weight from each edge in $B$. Every old maximum
cut loses at least $4|B|/5$. The new ratio is at most
\begin{align*}
 \frac{m-4|B|/5}{W-|B|}<\frac mW,
\end{align*}
since $5m<4W$ and $W>|B|$. This contradicts minimality of the ratio.

Under the hypothesis of (ii), move one unit of weight from $h$ to $f$.
No maximum cut gains weight, since none contains $f$ without $h$. If the converse
failed, some maximum cut would contain $h$ without $f$ and lose weight.
This gives a smaller ratio or the same ratio with fewer maximum cuts,
a contradiction. \qed

\bigskip

Fix the counterexample with even weights chosen in the proof of
Lemma~\ref{lem2.3}, and write $W=w(G)$. Taking $B=\{e\}$ in (i) shows
that each edge $e$ is bad in some maximum cut.

Take a maximum cut missing an edge $h$ at $v$. Reversing $v$ cannot improve the cut,
so $w_h\leq w(\delta(v)\setminus\{h\})$. Thus $G$ has minimum degree at least two,
the weights at a degree-two vertex are equal, and those at a cubic vertex
satisfy the triangle inequalities.

Call a cubic vertex {\it strict} if its three triangle inequalities are strict.
Otherwise it is {\it tight}: among its incident edges $h,a,b$ there is a unique
one, say $h$, with $w_h=w_a+w_b$. We call $h$ {\it heavy} and $a,b$ {\it light} at that vertex.
A degree-two vertex is also tight; choose either incident edge as heavy and the other as light.
Keep these choices fixed. A strict vertex makes no heavy choice.

In a maximum cut, the total bad weight at any vertex is at most the total
good weight there, since we could otherwise reverse the vertex.
If two incident edges $a,b$ are bad, there must be a third edge $h$, and
$w_a+w_b\leq w_h\leq w_a+w_b$ by local optimality and the triangle inequality.
Thus the vertex is tight, $a,b$ are light, and $h$ is heavy and good.
In particular, a strict vertex has at most one bad edge.
At any tight vertex, including one of degree two, a bad heavy edge forces
all light edges to be good. Reversing the vertex then preserves the cut weight.

At each end of an edge, record whether the end is strict or the edge is heavy
or light there. We call the edge an $A$-, $H$- or $J$-edge if one end is
strict and the other is strict, heavy or light, respectively. If both ends
are tight, the edge has type $M$, $D$ or $F$ according as it is heavy at
both ends, one end or neither end.
At a tight vertex the heavy edge is the {\it parent} of each light edge,
and the light edges are its {\it ports} there.

\begin{lem}\label{lem2.4}
The following restrictions hold.
\begin{itemize}
 \item[(i)] A strict vertex is incident with at most one $J$-edge.
 \item[(ii)] The parent of a $J$- or $D$-edge is of type $H$ or $M$.
 \item[(iii)] An $F$-edge cannot have two $D$-parents.
\end{itemize}
\end{lem}

\pf Call two edges {\it incompatible} if no maximum cut misses both.
By Lemma~\ref{lem2.3}(i), a set $B$ of pairwise incompatible edges
has at most four members: some maximum cut misses more than $|B|/5$ members
if $B\ne\emptyset$, but it can miss at most one. Moreover, $B$ is a forest.
Otherwise it contains a $4$-cycle, since $G$ is triangle-free. A maximum cut
would miss at most one edge of that cycle and, by parity, none, contrary
to Lemma~\ref{lem2.3}(i) applied to a single edge.

We use the following extension rule:
if a tight vertex $v$ meets just one member $f$ of $B$ and $f$ is light at $v$,
we may add its parent $h$ to $B$. Indeed, in any maximum cut missing $h$,
the edge $f$ is good. Reversing $v$ makes $f$ bad, preserves the cut weight
and leaves $B\setminus\{f\}$ unchanged. Since no other member can be bad
together with $f$, every member of $B$ was good before the reversal.

In particular, extending a path this way at an endpoint always gives a
longer path, since the new edge cannot close a cycle.

Start with the three edges at a strict vertex $v$. They are pairwise incompatible.
If $vu$ is a $J$-edge, add its parent $uz$ at $u$. Since the enlarged set is a forest, $z$ and the other two neighbors of $v$
each meet just one of its four edges. A second $J$-edge
at $v$, or $uz$ being light at $z$, would therefore allow a fifth edge to be
added. This proves (i) and the assertion in (ii) for $J$-edges.

Suppose a $D$-edge $uv$, heavy at $u$, has a $D$-parent $vz$, heavy at $v$.
Choose a neighbor $y\ne v$ of $u$. It is tight, since otherwise $yu$ would
be a $J$-edge with a $D$-parent. If $yu$ is heavy at $y$, choose any neighbor
$x\ne u$ of $y$, which exists since $d_G(y)\geq2$. Otherwise let $yx$ be heavy
at $y$. One of $xy,yu$ is heavy and the other is light at $y$, so they are incompatible. Extend $xyu$ successively at $u,v,z$:
the arriving edges $yu,uv,vz$ are light at the respective vertices, and after
each extension we still have a path. The resulting five edges contradict the bound on $|B|$, proving (ii).

Finally, if an $F$-edge has two $D$-parents, extend it at both ends by its
parents. Each parent is light at its new endpoint, so we may extend at both
ends once more, again giving five edges. This proves (iii). \qed

\begin{figure}[t]
\centering
\begin{tikzpicture}[scale=0.82, every node/.style={font=\small},
 >={Stealth[length=5.8pt,width=5pt]},
 chosen/.style={line width=0.7pt,postaction={decorate},
   decoration={markings,mark=at position 0.64 with {\arrow{>}}}},
 mutual/.style={thick,postaction={decorate},
   decoration={markings,mark=at position 0.22 with {\arrowreversed{>}},
                        mark=at position 0.78 with {\arrow{>}}}},
 strict/.style={circle,draw,fill=white,inner sep=2.5pt},
 tight/.style={circle,draw,fill=black,inner sep=1.8pt}]
 \node[strict,label=above:$v$] (s) at (0,2) {};
 \node[tight] (a) at (-1.3,0.9) {};
 \node[tight] (b) at (0,0.9) {};
 \node[tight] (c) at (1.3,0.9) {};
 \node[tight] (a1) at (-1.8,-0.2) {};
 \node[tight] (a2) at (-0.8,-0.2) {};
 \foreach \x in {a,b,c} \draw[chosen] (\x)--(s);
 \foreach \x in {a1,a2} \draw[chosen] (\x)--(a);
 \draw[dashed] (a1)--(-2.4,-0.65); \draw[dashed] (a2)--(-0.25,-0.65);
 \draw[dashed] (b)--(0.4,0.25); \draw[dashed] (c)--(1.8,0.2);
 \node at (0,-1.46) {(a) strict vertex with $H$-edges};
 \begin{scope}[xshift=3.5cm]
 \node[tight] (u) at (4,0.8) {}; \node[tight] (v) at (6,0.8) {};
 \draw[mutual] (u)--node[above=5pt] {$M$} (v);
 \node[tight] (u1) at (3.4,-0.2) {}; \node[tight] (u2) at (4.5,-0.2) {};
 \node[tight] (v1) at (5.5,-0.2) {}; \node[tight] (v2) at (6.6,-0.2) {};
 \foreach \x in {u,v}
  \foreach \i in {1,2} \draw[chosen] (\x\i)--(\x);
 \node at (5,-1.46) {(b) an $M$-edge with $D$-ports};
 \end{scope}
\end{tikzpicture}
\caption{Open vertices are strict and filled vertices are tight. Each arrow
points along the heavy edge chosen at its tail. Dashed segments are light
at the displayed ends. Only selected edges are shown.}
\label{fig2}
\end{figure}

In particular, following heavy choices leads to a strict vertex or a mutually
chosen edge after at most one $D$-edge (see Figure~\ref{fig2}).
An \emph{escape} on a $5$-cycle is a tight vertex whose heavy edge is not
on that cycle. See Figure~\ref{fig3} for an illustration.
\begin{lem}\label{lem2.5}
Every $5$-cycle has two adjacent escapes.
\end{lem}

\pf Suppose that a $5$-cycle $C$ has no adjacent escapes.
By Lemma~\ref{lem2.3}(i), some maximum cut misses more than one edge of $C$.
Since every cut meets $C$ in an even number of edges, at least three edges of $C$ are bad in this cut.
Two of them must be consecutive. Write $C=v_0v_1v_2v_3v_4v_0$ and
$e_i=v_iv_{i+1}$, with indices taken modulo five, so that $e_4$ and $e_0$ are bad.

The two bad edges at $v_0$ must be light, so $v_0$ is an escape and its heavy
edge $h$ is good. Neither $v_1$ nor $v_4$ is an escape. Hence whenever $e_4,e_0$
are bad in a maximum cut, $e_1$ and $e_3$ must be good: another consecutive
bad pair would make $v_1$ or $v_4$ an escape. Parity now forces $e_2$ to be bad.
Now consider any maximum cut in which $h$ is bad. Both $e_4$ and $e_0$ are good,
and reversing $v_0$ makes both bad without changing the cut weight or the status of $e_2$.
Thus every maximum cut missing $h$ misses $e_2$. By Lemma~\ref{lem2.3}(ii),
the converse holds, contradicting the first cut, in which $e_2$ is bad and $h$ is good. \qed

\begin{figure}[htb]
\vspace{15pt}
\centering
\begin{tikzpicture}[scale=1.05,every node/.style={font=\small},
 dot/.style={circle,draw,fill=white,inner sep=2pt},
 escape/.style={circle,draw,fill=black!20,inner sep=2.5pt}]
 \node[escape,label=left:$v_0$] (v0) at (-0.8,1.3) {};
 \node[escape,label=right:$v_1$] (v1) at (0.8,1.3) {};
 \node[dot,label=right:$v_2$] (v2) at (1.3,-0.2) {};
 \node[dot,label=below:$v_3$] (v3) at (0,-1.1) {};
 \node[dot,label=left:$v_4$] (v4) at (-1.3,-0.2) {};
 \draw (v0)--node[below] {$e_0$}(v1)
  --node[left] {$e_1$}(v2)--node[above left] {$e_2$}(v3)
  --node[above right] {$e_3$}(v4)--node[right] {$e_4$}(v0);
 \draw[very thick,->] (v0)--node[left] {$h_0$}(-1.5,2.2);
 \draw[very thick,->] (v1)--node[right] {$h_1$}(1.5,2.2);
 \node[align=left,anchor=west] at (2.2,0.55)
  {$e_4\to h_0\to e_0$ at $v_0$\\[3pt]
   $e_0\to h_1\to e_1$ at $v_1$\\[5pt]
   Two turns replace one\\at each escape.};
\end{tikzpicture}
\caption{Adjacent escapes on a $5$-cycle. At each of $v_0,v_1$ both cycle
edges are light. Passing from one to the other via the heavy edge uses
two turns instead of one. The arrows indicate
heavy choices.}
\label{fig3}
\end{figure}

\section{A signed graph associated with the counterexample}

In this section, we construct a {\it signed graph}, that is, a graph whose
edges have signs in $\{-1,1\}$. We exclude short negative cycles and then
use independent sets in $G$ to reverse selected signs simultaneously.

A {\it turn} at $v$ is an unordered pair $ef$ of distinct edges incident with $v$.
The {\it turn graph} $R$ initially has vertex set $E(G)$.
At a strict vertex, retain all three turns; at a tight vertex, retain only
heavy--light turns. Each retained turn $ef$ gives the edge $ef$ of $R$.
Write $t_{ef}$ for the weight of a turn $ef$. To charge $w_e$ for a
disagreement at one end of $e$, the turn weights involving $e$ there
must sum to $w_e$. For three incident edges $e,f,g$ these equations give
\begin{align}\label{eqn1}
 t_{ef}=\frac{w_e+w_f-w_g}{2}.
\end{align}
At a vertex of degree two, assign its unique turn the common weight of its two edges.
All turn weights are integers since the edge weights are even. By~\eqref{eqn1},
they are positive at a strict vertex. At a tight vertex, a heavy--light
turn has the weight of its light edge and a light--light turn has weight
zero. Thus, at either end of $e$, the turns involving $e$ have total weight $w_e$.

Choose $\varepsilon_{u,e}=-\varepsilon_{v,e}\in\{-1,1\}$ for every edge $e=uv$.
Assign the turn $ef$ at $v$ the sign $\sigma_{ef}=\varepsilon_{v,e}\varepsilon_{v,f}$.
At a strict vertex, the three turns form a triangle with sign product $1$;
at a cubic tight vertex, the two retained turns form a path of length two.

For each degree-two vertex $v$ with heavy edge $h$, attach a new path
$h\,p_v\,q_v$ at $h$ in $R$ (see Figure~\ref{fig4}). Call $p_v$ an
{\it auxiliary port} with parent $h$ and $q_v$ an {\it auxiliary leaf}.
Set $w_{p_v}=w_{q_v}=t_{hp_v}=t_{p_vq_v}=0$ and
$\sigma_{hp_v}=\sigma_{p_vq_v}=1$. These edges contribute to degrees and distances in $R$ but are not turns.
They ensure that every heavy edge has two ports at its heavy end, even
when that end has degree two. Summing the turn weights at both ends of
each edge, then counting each turn twice, gives
\begin{align}\label{eqn2}
 \sum_{f:ef\in E(R)}t_{ef}=2w_e\quad(e\in V(R)),\qquad
 \sum_{ef\in E(R)}t_{ef}=W.
\end{align}

The sign of a walk in $R$ is the product of its edge signs.
A walk is {\it positive} or {\it negative} according as its sign is $1$ or $-1$.

\begin{figure}[t]
\centering
\begin{tikzpicture}[scale=0.85,every node/.style={font=\small},
 panel/.style={align=center,anchor=north},
 dot/.style={circle,draw,fill=white,inner sep=2pt}]
 \node[dot,label=above:$e$] (e) at (0,1.5) {};
 \node[dot,label=left:$f$] (f) at (-1,0) {};
 \node[dot,label=right:$g$] (g) at (1,0) {};
 \draw (e)--(f)--(g)--(e);
 \node[panel] at (0,-0.99) {(a) strict vertex\\three retained turns};
 \node[dot,label=above:$h$] (h) at (6,1.5) {};
 \node[dot,label=left:$a$] (a) at (5,0) {};
 \node[dot,label=right:$b$] (b) at (7,0) {};
 \draw (h)--node[left] {$w_a$} (a);
 \draw (h)--node[right] {$w_b$} (b);
 \draw[dashed] (a)--node[below] {$0$} (b);
 \node[panel] at (6,-0.99) {(b) tight vertex\\$w_h=w_a+w_b$};
 \node[dot,label=above:$h$] (h2) at (11.5,1.5) {};
 \node[dot,label=left:$a$] (a2) at (10.5,0) {};
 \node[dot,label=below:$p_v$] (p) at (12.1,0) {};
 \node[dot,label=right:$q_v$] (q) at (13.5,0) {};
 \draw (h2)--node[left] {$w_a$} (a2);
 \draw[densely dotted,thick] (h2)--node[right] {$0$} (p)--node[above] {$0$} (q);
 \node[panel] at (12,-0.99) {(c) degree-two vertex\\$w_h=w_a$};
\end{tikzpicture}
\caption{The contribution of one vertex of $G$ to $R$. Solid edges are retained turns.
The dashed turn is omitted. Dotted edges form the auxiliary path at a degree-two vertex.}
\label{fig4}
\end{figure}

The auxiliary paths lie on no cycle. Every triangle of $R$ comes from a strict vertex:
three pairwise incident edges of $G$ either form a star or a triangle, and $G$ is triangle-free.
We call these triangles {\it local triangles}. They are positive, and no edge of $R$ belongs to two of them.

\begin{lem}\label{lem3.1}
The signed turn graph $R$ has no negative cycle of length at most six.
\end{lem}

\pf Suppose there is a negative cycle of length $k\leq6$. Its vertices are edges
$e_1,\ldots,e_k$ of $G$. Let $v_i$ be the common end of $e_i,e_{i+1}$, with indices
taken modulo $k$. The sign of the cycle is
\begin{align*}
 \prod_i\varepsilon_{v_{i-1},e_i}\varepsilon_{v_i,e_i}.
\end{align*}
The factor for $e_i$ is $+1$ if $v_{i-1}=v_i$, and $-1$ otherwise.
In the latter case, $e_i$ joins $v_{i-1}$ to $v_i$ in $G$. Keeping these
steps and suppressing the stays gives a closed walk in $G$ of odd length $q\leq k$.
It contains an odd cycle, so $5\leq q\leq6$ and $q=5$. The entire walk must
be this $5$-cycle, since no shorter odd cycle is possible.

By Lemma~\ref{lem2.5}, the projected cycle has at least two escapes.
At each escape $v$, the incoming and outgoing cycle edges are both light at $v$.
Between these two steps all turns in the original sequence are at $v$.
The light--light turn is absent, so this sequence must use the heavy edge
at $v$ between them. That edge accounts for a stay at $v$.
Distinct escapes require distinct stays, giving $k\geq q+2=7$, a contradiction. \qed

\bigskip

The {\it turn degree} of $e\in E(G)$ is its degree $d_R(e)$ in $R$.
Counting the auxiliary port at a degree-two vertex, a strict or heavy end
contributes two neighbors in $R$ and a light end contributes one.
Thus $A$-, $H$- and $M$-edges have turn degree four, $D$- and $J$-edges
have turn degree three, and $F$-edges have turn degree two.
The vertex $e$ of $R$ lies in one local triangle for each strict end of $e$ in $G$.
We now use degrees in $R$ unless otherwise indicated.
By Lemma~\ref{lem2.4}(i) and (ii), a $J$-edge has three neighbors of degree four:
its parent and the other two edges at its strict end. A $D$-edge has a parent
of degree four and two ports of degree two, since neither a $D$- nor a $J$-edge
can have a $D$-parent. By Lemma~\ref{lem2.4}(iii), an $F$-edge has at least
one parent of degree four: every parent has type $H$, $M$ or $D$.

We distinguish two types of $F$-edges: type $C$ if the two parents have turn degrees
$4,4$, and type $E$ if they have turn degrees $3,4$ in either order.
In particular, every nonauxiliary port of a $D$-edge has type $E$.
Each tight end of an $H$- or $M$-edge has two ports, each either auxiliary or of type $C,E,D,J$.

We now show how to obtain a cut of $G$ from a sign assignment on $R$.
Let $\mathbf x=(x_i)_{i\in V(R)}$ be a sign assignment, with each $x_i\in\{-1,1\}$.
A retained turn $ij$ is {\it satisfied} if $x_ix_j=\sigma_{ij}$ and
{\it unsatisfied} otherwise. Write $\operatorname{sat}(\mathbf x)$ for the total weight
of satisfied turns and $i\sim j$ for adjacency in $R$.
Throughout, $\mathbb E$ denotes the arithmetic mean over a nonempty finite
list, with repetitions allowed. For a list of sign assignments and $e\in E(G)$, put
\begin{align}\label{eqn3}
 L_e=\sum_{f\sim e}t_{ef}\sigma_{ef}x_f,\qquad
 \Phi_e=3\mathbb E(x_eL_e)+8\mathbb E|L_e|.
\end{align}

\begin{lem}\label{lem3.2}
For every list of sign assignments,
\begin{align}\label{eqn4}
 \mac(G)\geq\frac W2+\frac1{44}\sum_{e\in E(G)}\Phi_e.
\end{align}
\end{lem}

\pf Assign to each incidence $(v,e)$, where $v$ is an end of $e$, the
{\it incidence sign} $\varepsilon_{v,e}x_e$. The two signs on each edge
are opposite, and a retained turn is satisfied exactly when its two incidence
signs agree. Each vertex chooses a majority sign among its incidences,
breaking ties arbitrarily. Use the chosen signs to define a cut.

At most one incidence at $v$ disagrees with the sign chosen by $v$.
If $(v,e)$ is such an incidence, the unsatisfied turns at $v$ are precisely
the retained turns involving $e$, of total weight $w_e$. This holds also in a tie at a degree-two vertex.
An edge of $G$ is bad precisely when there is a disagreement at just one end.
Charging $w_e$ for each disagreeing incidence counts a bad edge once and
a cut edge either twice or not at all. The total charge is the weight of
the unsatisfied turns, namely $W-\operatorname{sat}(\mathbf x)$ by~\eqref{eqn2}.
Hence $\mac(G)\geq \operatorname{sat}(\mathbf x)$ for every assignment.

Now fix $\mathbf x$. Ignore the auxiliary edges of $R$ throughout this
calculation, as they have weight zero. Each remaining turn $ef$ contributes
$t_{ef}(1+\sigma_{ef}x_ex_f)/2$ to $\operatorname{sat}(\mathbf x)$.
Summing over turns and computing the gain $g_e$ from reversing $x_e$ alone, we obtain
\begin{align*}
 \operatorname{sat}(\mathbf x)=\frac W2+\frac14\sum_{e\in E(G)}x_eL_e,\qquad
 g_e=-x_eL_e,
\end{align*}
since each term $t_{ef}\sigma_{ef}x_ex_f$ occurs twice in $\sum_e x_eL_e$
and changes sign when just $x_e$ is reversed.
The difficulty with reversing all profitable signs at once is that two reversals
on an unsatisfied turn cancel each other. To prevent this, let $v^+(e)$ be the end
of $e$ with positive incidence sign.
Group the profitable reversals by $v^+(e)$. Our connected graph is
neither exception by Lemma~\ref{lem2.2}. In the list from Theorem~\ref{theo2.1},
each vertex occurs in at least $4/11$ of the sets. Hence some independent
set $I$ accounts for at least $4/11$ of the total gain $\sum_e\max\{g_e,0\}$.
Reverse all profitable signs with $v^+(e)\in I$ simultaneously to obtain $\mathbf x'$.

An unsatisfied turn $ef$ cannot have both signs reversed: the incidence signs
at the common end are opposite, so one of $v^+(e),v^+(f)$ is that end and
the other is adjacent to it, contradicting the independence of $I$.
A satisfied turn with both signs reversed contributes zero instead of
$-2t_{ef}$ to the gain. All other turns contribute exactly the sum of their
individual changes. Thus the simultaneous gain is at least the sum of
the selected gains. Applying the majority rule to $\mathbf x'$ and using
$2\max\{g_e,0\}=|L_e|-x_eL_e$, we obtain
\begin{align*}
 \mac(G)\geq \operatorname{sat}(\mathbf x)+\frac4{11}\sum_{e\in E(G)}\max\{g_e,0\}
 =\frac W2+\sum_{e\in E(G)}\left(\frac3{44}x_eL_e+\frac2{11}|L_e|\right).
\end{align*}
Averaging over $\mathbf x$ proves the lemma. \qed

\section{A local choice of signs}

In this section, we choose signs to make both terms in~\eqref{eqn3} large.
For $x_e L_e$ we want the signs $\sigma_{ei}x_i$ at the neighbors of $e$ to
agree with $x_e$, and for $|L_e|$ we want them to agree with one another.

We use a majority rule in which vertices at distance at most two supply the
votes. This allows even nonadjacent neighbors of $e$ to use each other's inputs.
It also explains the bound six in Lemma~\ref{lem3.1}: each vote reaching $e$
through a neighbor travels at most three steps, so two routes for the same
vote cannot assign it opposite signs.

For $i\in V(R)$, write $N(i)=N_R(i)$, $d_i=d_R(i)$ and let $N_2(i)$
consist of the vertices at distance two from $i$ in $R$.
For $i\in E(G)$, let $m_i$ be the number of local triangles containing $i$. Then
\begin{align}\label{eqn5}
 |N_2(i)|\leq\sum_{j\sim i}(d_j-1)-2m_i.
\end{align}
Indeed, of the two-step walks starting at $i$ without a backtrack, precisely
$2m_i$ end in $N(i)$, and each vertex of $N_2(i)$ is reached at least once.

For each nonleaf $i$, choose $\ell_i\geq |N_2(i)|$ to be the number of
votes of weight two. For types $C,E,D,J$, take the bounds in~\eqref{eqn5},
namely $6,5,5,7$, respectively. Assign an auxiliary port type $C$ if its parent
has degree four, and type $E$ otherwise, with the corresponding $\ell_i$.
This suffices since only its parent's other neighbors are at distance two.

For $d_e=4$, write $B,B'$ for the two neighbor pairs of $e$, calling
each pair strict or tight according to its end in $G$.
At a tight end, let $\nu(B)$ count the ports of type $D$ or $J$. At a strict end,
let $\nu(B)$ count the neighbors of degree four. Thus $\nu(B)$ is one or two at
a strict end by Lemma~\ref{lem2.4}. At a tight end the two neighbors
have degrees two or three, and at a strict end they have degrees three or
four. Subtracting two for the local triangle in the latter case, we get
$2+\nu(B)$ from $B$ in either case. Thus the right side of~\eqref{eqn5}
is $4+\nu(B)+\nu(B')$. Put $\ell_e=6$ if $\nu(B)+\nu(B')\leq2$ and
$\ell_e=8$ otherwise. We call $e$ a $V_6$- or $V_8$-edge accordingly.

Assign each vertex $i$ of $R$ an input sign $Z_i$ and each nonleaf $i$ a set
$\mathcal P_i$ of $\ell_i-|N_2(i)|$ {\it private} signs used only at $i$.
Take every assignment of $1,-1$ to the inputs once. For $d_i=2,3,4$ use
$(a_i,b_i)=(3,3),(4,3),(7,5)$, respectively, and put
\begin{align}\label{eqn6}
 x_i=\operatorname{sgn}\left(a_i Z_i+b_i\sum_{j\sim i}\sigma_{ij}Z_j
 +2\sum_{k\in N_2(i)}\sigma^{(2)}_{ik}Z_k+2\sum_{Z\in\mathcal P_i}Z\right).
\end{align}
Set $x_{q_v}=Z_{q_v}$ at auxiliary leaves; only their inputs matter.
Here $\operatorname{sgn}$ takes values $1,-1$ on positive and negative
numbers, respectively. The sum has the parity of $a_i+d_ib_i$, which is odd.
The factor $\sigma^{(2)}_{ik}$ is the sign of a shortest path from $i$ to $k$.
This is well defined: every closed walk of length at most six is positive by
Lemma~\ref{lem3.1}, since splitting at repeated vertices reduces
it to cycles and backtracks.

For example, let $Z_i=1$. If $d_i=2$ or $4$ and the signed neighbor sum
is $-2$, then $a_i-2b_i=-3$. Thus $x_i=1$ exactly when the other $\ell_i$
signs sum to at least two before doubling. If $d_i=3$ and the neighbor
sum is $-1$, then $a_i-b_i=1$, so the remaining odd number of signs
decides the outcome.

Fix $e\in E(G)$ and consider the outputs $x_e$ and $s_i=\sigma_{ei}x_i$
for $i\in N(e)$. Whenever the same input $Z_k$ occurs in several of these
outputs, its coefficients have the same sign. Indeed, the coefficient signs
are products along walks from $e$ to $k$ of length at most three, and any
two such walks give a positive closed walk. Replacing some signs by
their negatives, we may therefore take all coefficients positive in this
local calculation; private inputs can be negated separately. These changes
permute the list of all sign assignments. We retain the notation $Z_k$
for the resulting inputs and use $z_k$ for a value of $Z_k$. Each output
is now nondecreasing in every input. This change of signs is local to $e$;
the averages in~\eqref{eqn3} are unchanged. An independent copy of an input is
a new sign whose two values are taken equally often for each fixed choice
of all the other signs.

\begin{lem}\label{lem4.1}
For the above outputs, one may split the occurrences of a common input
into groups and assign each group an independent copy of that input.
This cannot increase the average product of two distinct outputs or
the average absolute value of a sum of outputs with nonnegative integer coefficients.
\end{lem}

\pf For signs $x,y$ we have $|x+y|=1+xy$, so it suffices to consider
absolute values. Split the input into two copies and fix all other inputs.
Each output uses at most one copy. By monotonicity the two groups contribute
$a\leq b$ and $c\leq d$, respectively, as their signs change from $-1$ to $1$.
Include any constant contribution in the first group. Before splitting,
only the sums $a+c,b+d$ occur, each half the time. Afterwards all four
choices occur equally often. Thus four times the decrease in the mean is
\begin{align*}
 |a+c|+|b+d|-|a+d|-|b+c|\geq0.
\end{align*}
Indeed, as an integer $r$ increases by one, $|r+d|-|r+c|$ increases by
two if $-d\leq r<-c$ and stays constant otherwise. Summing these increments
from $a$ to $b$ proves the inequality. Average over the fixed inputs and
repeat for further splits. \qed

\bigskip

We may split differently for $\mathbb E(x_es_i)$ and $\mathbb E|L_e|$.
In each case we split before fixing any signs or sums. Even if several
two-step walks reach the same vertex, its input occurs only once per
output. The private signs keep the number of weight-two inputs equal to
$\ell_i$.

\section{Counting pairs of signs}

In this section, we split the contribution of each turn between its ends.
This will settle all edges of turn degree two or three.

Write $S(n)$ for the sum of $n$ fresh signs, with $S(0)=0$.
Different such sums use disjoint inputs unless we explicitly share a sum. The value $2r-n$
occurs $\binom nr$ times among the $2^n$ assignments. At a nonleaf $i$
write $z$ for the central input, $u$ for the sum of the neighbor inputs
and $v$ for the sum of the fixed inputs of weight two, after the local
sign changes. With $n$ inputs of weight two still free, the mean output is
\begin{align}\label{eqn7}
 H_{i,n}(z,u,v)=2^{-n}\sum_{r=0}^n\binom nr
 \operatorname{sgn}\bigl(a_i z+b_i u+2(v+2r-n)\bigr).
\end{align}
Here $u\equiv d_i\pmod 2$, so the argument is never zero. To evaluate the
mean, subtract twice the fraction of assignments for which
$4r<2n-a_i z-b_i u-2v$ from one. We take all averages exactly and round
only the final bounds, down for lower bounds and up for upper bounds.

Consider an edge $ij$ of $R$ not incident with an auxiliary leaf. Take
$i\in E(G)$ and apply the sign changes of Section~4 at $i$ to the outputs
$x_i,\sigma_{ij}x_j$. If $ij$ lies in a triangle $ijk$, let $\delta=1$, $q=d_k$, $n_*=q-2$, and let
$z_*$ denote the input at $k$. Otherwise put $\delta=q=n_*=z_*=0$.
Set $n_i=d_i-1-\delta$ and $n_j=d_j-1-\delta$. We use the independent sums
\begin{align*}
 z_i=S(1),\quad z_j=S(1),\quad z_*=S(\delta),\quad
 U_i=S(n_i),\quad U_j=S(n_j),\quad U_*=S(n_*).
\end{align*}
Thus $U_i,U_j$ use the neighbors of $i,j$ outside the edge or triangle.
The sum $U_*$ uses the outside neighbors of $k$ on a triangle and is zero
otherwise. Off a triangle the two outside sets are disjoint, for a common
neighbor would complete a triangle. On a triangle the three outside sets
are pairwise disjoint: a common neighbor of two triangle vertices would
put the edge joining them in a second triangle.
Each outside neighbor of $j$ or, when present, of $k$ is at distance two
from $i$, and similarly with $i,j$ interchanged.

Keep these inputs in common and split every other shared input by
Lemma~\ref{lem4.1}. Of the $\ell_i$ inputs of coefficient two at $i$,
exactly $n_j+n_*$ have now been specified. These are distinct members
of $N_2(i)$, so $n_j+n_*\leq |N_2(i)|\leq\ell_i$. The remaining
$\ell_i-n_j-n_*$ are private to $i$, and similarly for $j$. For fixed common inputs, the private choices
at $i$ and $j$ form a Cartesian product. Thus the mean of the product is the
product of the two means $A_i,A_j$. Averaging over the common inputs gives
\begin{align}\label{eqn8}
 \mathbb E(x_i\sigma_{ij}x_j)&\geq \tau(i,j;q):=\mathbb E(A_i A_j),\\
 A_i&=H_{i,\ell_i-n_j-n_*}(z_i,z_j+z_*+U_i,U_j+U_*),\notag\\
 A_j&=H_{j,\ell_j-n_i-n_*}(z_j,z_i+z_*+U_j,U_i+U_*).\notag
\end{align}
For $hp_v$, take $i=h$, $j=p_v$ and $q=0$. We write $i=D$ to mean
that $i$ has type $D$, and similarly for the other types.

For example, take $i=D$ and $j=E$. Negating all inputs negates both
outputs, so we may fix $z_i=1$. For $U_i=-2,0,2$, averaging $A_iA_j$
over $U_j=\pm1$ using~\eqref{eqn7} gives the following triples for
$z_j=1$ and $z_j=-1$, respectively:
\begin{align*}
 (0.140625,0.828125,1),\qquad (0.4375,0.28125,0.5).
\end{align*}
Weighting each triple by $(1,2,1)/4$ and averaging the results gives
$\tau(D,E;0)=0.537109375$.

Each positive-weight turn $ei$ contributes $3t_{ei}\mathbb E(x_e\sigma_{ei}x_i)$
twice to the sum of the terms $3\mathbb E(x_eL_e)$ in~\eqref{eqn3}, once from each end.
We may thus allocate amounts $\gamma_{ei}t_{ei}$ to $e$ and $\gamma_{ie}t_{ei}$ to $i$
provided $\gamma_{ei}+\gamma_{ie}\leq6\tau(e,i;q)$, where $q$ is the last argument
in~\eqref{eqn8}. An equal split would ignore the fact that the two ends may
receive very different contributions from $8\mathbb E|L_e|$. We choose the
split so that both ends can meet their targets. We illustrate the choice of
$1.53$ after Lemma~\ref{lem5.1}.

For $d_e=4$, write $J_s,J_t$ for a $J$-neighbor at a strict or tight end of $e$,
respectively. Write $V$ for either $V_6$ or $V_8$. The first two numerical columns
give our choices of $\gamma_{ei}$; the last two give lower bounds from~\eqref{eqn8}.
In the last two rows, $q$ is the degree of $i$'s partner in the pair.
\begin{align}\label{eqn9}
 \begin{array}{c|c|cc|cc}
 &&\multicolumn{2}{c|}{\gamma_{ei}}&\multicolumn{2}{c}{\tau(e,i;q)\ \text{at least}}\\
 i&q&e=V_6&e=V_8&e=V_6&e=V_8\\ \hline
 C&0&1.53&1.37&0.548&0.530\\
 E&0&1.80&1.65&0.587&0.567\\
 D&0&2.25&2.05&0.591&0.569\\
 J_t&0&1.96&2.02&0.546&0.527\\
 J_s&4&1.55&1.35&0.611&0.588\\
 V&3&1.74&1.67&0.581&0.559\\
 V&4&1.83&1.75&0.610&0.585
 \end{array}
\end{align}
For a pair of neighbors we juxtapose their type symbols, allowing
repetition and disregarding order. We abbreviate $V_6,V_8$ to $6,8$
in such pairs. For the last two rows of~\eqref{eqn9} the bounds
from~\eqref{eqn8} for $66,68,88$, in that order, are $0.604,0.581,0.559$
for $q=3$ and $0.636,0.610,0.585$ for $q=4$.
When $d_e=d_i=4$, the last two rows show that each of $\gamma_{ei}$ and
$\gamma_{ie}$ is at most $3\tau(e,i;q)$, so their sum is at most $6\tau(e,i;q)$.
When $d_e=4$ and $d_i<4$, assign $i$ the remainder
$\gamma_{ie}=6\tau(e,i;q)-\gamma_{ei}$.
The only positive-weight turns with both turn degrees below four join
a $D$-edge to an $E$-edge: a $J$-edge has only degree-four neighbors,
and an $F$-edge is adjacent only to its parents. Assign each end $3\tau(D,E;0)$ per unit
weight. Set any unspecified allocation on a zero-weight edge of $R$ to zero.

For $e\in E(G)$, put
\begin{align}\label{eqn10}
 P_e=\sum_{i\sim e}\gamma_{ei}t_{ei}+8\mathbb E|L_e|.
\end{align}
By~\eqref{eqn3} and~\eqref{eqn8}, $\sum_e\Phi_e\geq\sum_e P_e$. In view of~\eqref{eqn4},
we need only show that $P_e\geq13.2w_e$ for each edge, since $44(4/5-1/2)=13.2$.

\begin{lem}\label{lem5.1}
If $e\in E(G)$ and $d_e<4$, then $P_e\geq13.2w_e$.
\end{lem}

\pf Choose a parent $u$ of $e$ with $d_u=4$, which exists by
Lemma~\ref{lem2.4}. Write $s_i=\sigma_{ei}x_i$ for $i\sim e$.
Since $e$ is light at the end with parent $u$, we have $t_{eu}=w_e$.
Let $N^*=N(e)\setminus\{u\}$. For each $v\in N^*$, put $\rho_v=t_{ev}/w_e$.
Then $\sum_{v\in N^*}\rho_v=1$, and $\rho_v=0$ for an auxiliary port.
Since $|\sum_{v\in N^*}\rho_v s_v|\leq1$, we have
\begin{align*}
 \left|s_u+\sum_{v\in N^*}\rho_v s_v\right|
 =s_u\left(s_u+\sum_{v\in N^*}\rho_v s_v\right)
 =1+\sum_{v\in N^*}\rho_v s_us_v.
\end{align*}
It therefore suffices to show that
\begin{align}\label{eqn11}
 \gamma_{eu}+\gamma_{ev}+8\mathbb E(s_us_v)\geq5.2
 \qquad(\rho_v>0).
\end{align}
Indeed, $L_e/w_e=s_u+\sum_{v\in N^*}\rho_v s_v$. Hence $P_e/w_e$ is
eight plus the weighted mean of the left side of~\eqref{eqn11} with weights $\rho_v$.

Fix $v\in N^*$ with $\rho_v>0$. Keep the inputs at $e$ and all its neighbors
in common and split the other shared inputs by Lemma~\ref{lem4.1}.
The turn $eu$ lies in no triangle, so $u$ is adjacent to no other neighbor
of $e$. Let $\beta=d_e-2$ and let $\alpha$ be one if $e$ has type $J$
and zero otherwise. If $\beta=1$, the third neighbor of $e$ is adjacent
to $v$ exactly when $\alpha=1$. Thus $u$ has $1+\beta$ specified inputs
at distance two, while $v$ has $1+\beta-\alpha$. Since reversing all
inputs preserves the product $s_us_v$, fix $Z_e=1$.
With $z_u,z_v=\pm1$, $z=S(\beta)$, $U_u=S(d_u-1)$ and $U_v=S(d_v-1-\alpha)$,
the same count as in~\eqref{eqn8} gives
\begin{align}\label{eqn12}
 \mathbb E(s_us_v)&\geq \xi_e(u,v):=\mathbb E(A_u A_v),\\
 A_u&=H_{u,\ell_u-1-\beta}(z_u,1+U_u,z_v+z),\notag\\
 A_v&=H_{v,\ell_v-1-\beta+\alpha}(z_v,1+\alpha z+U_v,z_u+(1-\alpha)z).\notag
\end{align}
In particular, the third sign $z$ is a first-neighbor input at $v$ for $J$
but a second-neighbor input there for $D$.

For fixed $z_u,z_v,z$ in~\eqref{eqn12}, average $A_u$ over $U_u$ and $A_v$ over $U_v$ separately.
Only four or eight products remain. The resulting lower bounds on $\xi_e(u,v)$
are as follows:
\begin{align*}
 \begin{array}{c|c|cc}
 e&v& u=V_6 & u=V_8\\ \hline
 C&V_6&0.212&0.205\\
 C&V_8&0.205&0.198\\
 E&D&0.240&0.232\\
 D&E&0.293&0.283\\
 J&V_6&0.253&0.244\\
 J&V_8&0.246&0.237
 \end{array}
\end{align*}
For example, for $e=D$ and $u=V_6$ we have $v=E$. In lexicographic order
of $(z_u,z_v,z)$ with $1$ before $-1$, the two lists of means are
\begin{align*}
 &(0.921875,0.78125,0.78125,0.53125,0.1875,-0.1875,-0.1875,-0.515625),\\
 &(1,0.875,0.5,0,0.875,0.375,0,-0.5).
\end{align*}
The mean of their products is $0.29345703125$.
For $e$ of type $C,E,D,J$, respectively, the neighbor $v$ has type $V,D,E,V$.
In the last case, $e$ is a $J_t$-neighbor of $u$ and a $J_s$-neighbor of $v$.
For $E$ and $D$, the turn $ev$ contributes $3\tau(D,E;0)>1.611$ per
unit weight. Using the rounded lower bounds in~\eqref{eqn9} and the
table above, the smallest bounds on the left side of~\eqref{eqn11}
come from $(u,v)=(8,8),(8,D),(8,E),(8,6)$, respectively. They are
\begin{align*}
 C:\quad &2(6\cdot 0.530-1.37)+8\cdot 0.198=5.204,\\
 E:\quad &(6\cdot 0.567-1.65)+1.611+8\cdot 0.232=5.219,\\
 D:\quad &(6\cdot 0.569-2.05)+1.611+8\cdot 0.283=5.239,\\
 J:\quad &(6\cdot 0.527-2.02)+(6\cdot 0.611-1.55)+8\cdot 0.244=5.210.
\end{align*}
This proves~\eqref{eqn11}. \qed

\bigskip

Consider, for instance, the share $g$ assigned to $V_6$ per unit weight on a turn
joining $V_6$ to $C$. For a $C$-edge with two $V_6$-parents, our bound in~\eqref{eqn11}
requires a sufficiently small $g$. At the other extreme, the estimate for a $V_6$-edge
with two $C$-neighbors at each end in \hyperlink{section.7}{Section~7}
requires a sufficiently large $g$. The two sufficient conditions are
\begin{align*}
 2(6\cdot 0.548-g)+8\cdot 0.212&\geq5.2, & g&\leq1.536,\\
 2g+13.8475-3.706&\geq13.2, & g&\geq1.52925.
\end{align*}
An equal split of $6\cdot 0.548$ would give $g=1.644$, too much for the first
estimate. The choice $g=1.53$ in~\eqref{eqn9} meets both conditions.

\section{Pairing the turns at an edge}

In this section, we group units of turn weight into blocks of size two or four
without loss when taking absolute values.

Fix an edge $e$ of turn degree four with neighbor pairs $B,B'$.
Since all triangles of $R$ are local, the edges of $R[N(e)]$ are precisely
the strict pairs. All other pairs of neighbors are at distance two via $e$.

Write $s_i=\sigma_{ei}x_i$ for $i\sim e$. To bound $\mathbb E|L_e|$, keep the five inputs indexed by $\{e\}\cup N(e)$
in common. For each strict pair $(i,j)$, also keep the inputs indexed by
$N(i)\setminus\{e,j\}$ and $N(j)\setminus\{e,i\}$ in common between $i,j$.
These two sets are disjoint and avoid $\{e\}\cup N(e)$, since no edge
of $eij$ belongs to a second triangle. Each vertex in the first set
is at distance two from $j$, and conversely for the second set.
Assign each remaining occurrence a separate copy of its input.
In particular, if an outside input is shared within both strict pairs,
the two pairs receive independent copies of it. Lemma~\ref{lem4.1}
allows all these separations (see Figure~\ref{fig5}).

\begin{figure}[htb]
\vspace{15pt}
\centering
\begin{tikzpicture}[every node/.style={font=\small},
 pt/.style={circle,draw,fill=white,minimum size=5mm,inner sep=1pt}]
 \foreach \x in {0,8}{
 \begin{scope}[xshift=\x cm]
 \node[pt] (e) at (0,0) {$e$};
 \node[pt] (i) at (-1.15,0.8) {$i$};
 \node[pt] (j) at (-1.15,-0.8) {$j$};
 \node[pt] (a) at (1.15,0.8) {$u$};
 \node[pt] (b) at (1.15,-0.8) {$v$};
 \draw (i)--(j)--(e)--(i) (a)--(e)--(b);
 \ifdim\x pt=0pt
 \node[pt] (p) at (0,1.7) {$p$};
 \draw[dashed] (i)--(p)--(a);
 \node at (0,-1.72) {(a) one input $Z_p$};
 \else
 \node[pt] (p) at (-1.85,1.7) {$p$};
 \node[pt] (q) at (1.85,1.7) {$p'$};
 \draw[dashed] (i)--(p) (a)--(q);
 \node at (0,-1.72) {(b) independent inputs $Z_p,Z_{p'}$};
 \fi
 \end{scope}}
 \draw[->,thick] (3.4,0.25)--(4.6,0.25);
\end{tikzpicture}
\caption{(a) before splitting, the outputs at $i,j,u$ share $Z_p$;
(b) after splitting, $i,j$ retain $Z_p$ as a first- and a second-neighbor
input, respectively, while $u$ receives an independent copy $Z_{p'}$.
Only the relevant edges are shown.}
\label{fig5}
\vspace{10pt}
\end{figure}

Continue to write $s_i$ for the outputs after splitting. By Lemma~\ref{lem4.1},
the resulting mean of $\left|\sum_{i\sim e}t_{ei}s_i\right|$ is a lower bound
on $\mathbb E|L_e|$; the allocations $\gamma_{ei}$ in~\eqref{eqn10} are fixed.
At each end of $e$, list $t_{ei}$ copies of each neighbor $i$ there.
The turn weights at each end sum to $w_e$, so both lists have length
$w_e$. An auxiliary port contributes no entry. All copies of $i$ carry the same
sign $s_i$ and the same allocation $\gamma_{ei}$.

\begin{lem}\label{lem6.1}
The two lists admit a partition into blocks, each containing either one entry
from each end or one copy of each of the four neighbors. The same partition
works for every sign assignment:
the absolute value of the total sign sum equals the sum of the absolute values
of the block sums.
\end{lem}

\pf While each list contains both of its neighbors, take one copy of each of
the four neighbors to form a block. Remove these copies and repeat. Pair the remaining entries arbitrarily across the two
lists, which still have equal lengths. All four-entry blocks have the same sum.
If a two-entry block has nonzero sum, its two signs agree. All other nonzero
two-entry sums have the same sign, since one remaining list consists of
copies of a single neighbor. Each four-entry block contains both neighbors
of that nonzero block, so its sum cannot have the opposite sign.
Thus there is no cancellation between blocks. \qed

\bigskip

In a fixed block, let $I\subseteq B$ and $I'\subseteq B'$ be the sets of
neighbors represented at its ends. Thus $a=|I|=|I'|$ is one or two.
Write $Y_I$ and $\gamma_I$ for the means of $s_i$ and $\gamma_{ei}$ over
$i\in I$, and similarly for $I'$. By Lemma~\ref{lem6.1}, the block contributes
$a(\gamma_I+\gamma_{I'}+8\mathbb E|Y_I+Y_{I'}|)$ to the lower bound on
$P_e$. Since each block uses $a$ entries from each list, the values of $a$
sum to $w_e$. It therefore suffices to show
\begin{align}\label{eqn13}
 \gamma_I+\gamma_{I'}+8\mathbb E|Y_I+Y_{I'}|\geq13.2.
\end{align}

Negating all inputs preserves $|Y_I+Y_{I'}|$, so fix $Z_e=1$. For the full pair $B=\{i,j\}$, even when
$|I|=1$, put $h=(Z_i+Z_j)/2$. Define $k$ similarly at $B'$.
Each half-sum takes values $-1,0,1$ with frequencies $c_{-1}=c_1=1/4$,
$c_0=1/2$. Each vertex in $B$ is at distance two from both vertices in $B'$.
Hence the outputs at $B$ depend on the signs at $B'$ only through their
sum $2k$, and conversely those at $B'$ use only $2h$ from $B$.
Once $h,k$ are fixed, the order of the signs at either end affects
only that end, even if $h=k=0$. Except for $Z_e$, which is fixed, all remaining inputs
have been separated between ends. The remaining choices therefore
form a Cartesian product.

Put $\delta=1$ at a strict end and $\delta=0$ at a tight end. List the pairs
$(z_i,z_j)$ with $z_i+z_j=2h$, and put $U_i=S(n_i)$, $U_j=S(n_j)$, where
$n_i=d_i-1-\delta$ and $n_j=d_j-1-\delta$. With these inputs fixed, the mean of $s_i$ is
\begin{align}\label{eqn14}
 A_i=H_{i,\ell_i-3+\delta-\delta n_j}
 (z_i,1+\delta z_j+U_i,\,2k+(1-\delta)z_j+\delta U_j).
\end{align}
Indeed, besides the two inputs at the opposite end, the specified second-neighbor
inputs at $i$ are $z_j$ at a tight end and the $n_j$ signs in $U_j$ at a strict
end. Interchange $i,j$ for $A_j$. The remaining inputs are private, so the
mean of $s_i s_j$ with these choices fixed is $A_iA_j$.

For fixed $h,k$, average over $U_i,U_j$ and the one or two orders of $z_i,z_j$.
Write
\begin{align}\label{eqn15}
 f_i(h,k)=\mathbb E A_i,\qquad
 m_B(h,k)=\frac{f_i(h,k)+f_j(h,k)}2,\qquad
 p_B(h,k)=\frac{1-\mathbb E(A_i A_j)}2.
\end{align}
Thus $p_B$ is the fraction of assignments for which $s_i\ne s_j$. The array
$f_i$ depends only on the type of $i$ and on whether the end is strict: at a
strict end, averaging over $U_j$ restores the $n_j$ private inputs in~\eqref{eqn14}.
At a tight end, one can average $A_i,A_j$ separately for each order. For example,
for $B=CC$ and $h=k=0$ the order $(1,-1)$ gives means $0.5,0.375$, interchanged
for $(-1,1)$. Hence $m_{CC}(0,0)=0.4375$ and $p_{CC}(0,0)=0.40625$.

At a strict end, we must form the products before averaging over $U_i,U_j$.
For example, for $B=88$, $h=k=0$ and $(z_i,z_j)=(1,-1)$, the values of $A_i,A_j$
with rows $U_i$ and columns $U_j$ in the order $-2,0,2$ are
\begin{align*}
 \begin{pmatrix}
 -0.875&-0.375&0.375\\
 0.375&0.875&1\\
 1&1&1
 \end{pmatrix},\qquad
 \begin{pmatrix}
 -1&-0.375&1\\
 -0.875&0.375&1\\
 -0.375&0.875&1
 \end{pmatrix}.
\end{align*}
The other order interchanges and transposes the arrays. Weighting rows and columns
by $(1,2,1)/4$ gives $m_{88}(0,0)=0.38671875$ and $p_{88}(0,0)=0.294921875$.

For fixed $h,k$, let $m_I(h,k)$ be the mean of $Y_I$ and $p_I(h,k)$ the
fraction of assignments with $Y_I=0$. If $I=\{i\}$, then $m_I=f_i$ and
$p_I=0$; if $I=B$, these are exactly $m_B,p_B$ in~\eqref{eqn15}.
Define $m_{I'},p_{I'}$ similarly for $Y_{I'}$, placing the half-sum at its
own end first. For $y,y'\in\{-1,0,1\}$, we have $|y+y'|=1+yy'$ unless
$y=y'=0$, when the right side is one too large. Since the choices at the
two ends are separate for fixed $h,k$, we obtain
\begin{align}\label{eqn16}
 \mathbb E|Y_I+Y_{I'}|=1+\sum_{h,k=-1}^1 c_hc_k
 \bigl(m_I(h,k)m_{I'}(k,h)-p_I(h,k)p_{I'}(k,h)\bigr).
\end{align}

\section{Estimating the two ends separately}

In this section, we prove~\eqref{eqn13}. The two ends interact only through
the products in~\eqref{eqn16}. Completing two squares lets us estimate each
end separately, using the same calculation for both block sizes.

\begin{lem}\label{lem7.1}
Every edge $e$ of turn degree four satisfies $P_e\geq13.2w_e$.
\end{lem}

\pf Fix a block with entries $I,I'$ as in~\eqref{eqn13}. For fixed $h,k$ write
$x=m_I(h,k)$, $y=m_{I'}(k,h)$, $u=p_I(h,k)$ and $v=p_{I'}(k,h)$.
For any numbers $\alpha,\beta$, we have
\begin{align*}
 2(xy-uv)
 &=(x+y-\alpha)^2+(u-v-\beta)^2+\alpha^2+\beta^2\\
 &\quad -(x-\alpha)^2-(u-\beta)^2-(y-\alpha)^2-(v+\beta)^2.
\end{align*}
Dropping the first two squares separates the terms at the two ends.
To use the same formula at both ends after interchanging $h$ and $k$, we take
$\alpha=\alpha_{hk}=\alpha_{kh}$ and $\beta=\beta_{hk}=-\beta_{kh}$.

Consider a block of four entries with $CJ_t$ at each end. The two squares
vanish if we take $\alpha=m_{CJ_t}(h,k)+m_{CJ_t}(k,h)$ and
$\beta=p_{CJ_t}(h,k)-p_{CJ_t}(k,h)$. This particular block has type $V_6$, since both ends have $\nu=1$.
A single $CJ_t$ end is also possible for type $V_8$ if the other end has $\nu=2$.
For all blocks, we use the following constants obtained by rounding
the two arrays for $CJ_t$ to tenths. The rows and
columns are indexed by $-1,0,1$ in that order:
\begin{align*}
 (\alpha_{hk})=
 \begin{pmatrix}
 -1.7&-0.5&0.8\\-0.5&0.8&1.7\\0.8&1.7&2
 \end{pmatrix},\qquad
 (\beta_{hk})=
 \begin{pmatrix}
 0&-0.1&0.1\\0.1&0&0.1\\-0.1&-0.1&0
 \end{pmatrix}.
\end{align*}
For the set $I$ of entries at the first end, put
\begin{align}\label{eqn17}
 K_I&=8\sum_{h,k=-1}^1 c_hc_k
 \bigl((m_I(h,k)-\alpha_{hk})^2+(p_I(h,k)-\beta_{hk})^2\bigr),\notag\\
 T_I&=13.8475+2\gamma_I-K_I.
\end{align}
Define $K_{I'},T_{I'}$ in the same way with the other end first.
Since $8+4\sum_{h,k}c_hc_k(\alpha_{hk}^2+\beta_{hk}^2)=13.8475$,
summing the inequality above in~\eqref{eqn16} gives
\begin{align}\label{eqn18}
 \gamma_I+\gamma_{I'}+8\mathbb E|Y_I+Y_{I'}|\geq\frac{T_I+T_{I'}}2.
\end{align}

We illustrate the calculation of $K_I$ for $I=B=CC$.
By~\eqref{eqn14} and~\eqref{eqn15}, the arrays of $m_I$ and $p_I$ are
\begin{align*}
 \begin{pmatrix}
 -0.875&-0.375&0.375\\
 -0.1875&0.4375&0.875\\
 0.5&0.875&1
 \end{pmatrix},\qquad
 \begin{pmatrix}
 0.1171875&0.4296875&0.4296875\\
 0.5&0.40625&0.1171875\\
 0.375&0.1171875&0
 \end{pmatrix}.
\end{align*}
The contributions of the three rows to $K_I$ are less than
$0.7881$, $1.5315$ and $1.3857$, respectively. Hence $K_I<3.706$. Thus for $e$ of type $V_6$ we have
$T_I>13.8475+2\cdot 1.53-3.706=13.2015$.

The same nine terms of~\eqref{eqn17} give the following upper bounds,
in the order indicated in each row. For one entry $i$ we use $(m_I,p_I)=(f_i,0)$.
For two entries, a tight end gives an unordered pair from $C,E,D,J_t$,
and a strict end gives a pair from $6,8,J_s$ other than $J_sJ_s$ by
Lemma~\ref{lem2.4}(i). We group these pairs by $\nu(B)$.
\begin{align*}
 \begin{array}{c|l|l}
 &\text{Types in }I&\text{Upper bounds on }K_I\\ \hline
 \text{One entry}& C,E,D,J_t,J_s,6,8
 &2.763,\ 2.708,\ 3.110,\ 3.447,\ 3.069,\ 3.519,\ 3.682\\
 \nu(B)=0 &CC,CE,EE&3.706,\ 3.636,\ 3.625\\
 \nu(B)=1 &CD,CJ_t,ED,EJ_t,6J_s,8J_s&3.892,\ 4.095,\ 3.845,\ 4.052,\ 3.607,\ 3.726\\
 \nu(B)=2 &DD,DJ_t,J_tJ_t,66,68,88&4.116,\ 4.322,\ 4.535,\ 3.798,\ 3.920,\ 4.044
 \end{array}
\end{align*}
For a single entry, the smaller applicable coefficient in~\eqref{eqn9}
suffices. The smallest bound, for $J_s$, is
$13.8475+2\cdot 1.35-3.069=13.4785$.
For two entries $i,j$, use $2\gamma_I=\gamma_{ei}+\gamma_{ej}$.
In a strict pair, the row for a degree-four neighbor is determined by
the degree of the other entry. If $e$ has type $V_6$, the smallest
lower bound is $13.2015$, from $CC$ as above.
If $e$ has type $V_8$, then $\nu(B)+\nu(B')\geq3$, so both values are positive
and at least one is two. The table gives $T_I\geq13.14$ for $\nu(B)=1$ and
$T_I\geq13.30$ for $\nu(B)=2$, with the smallest bounds coming from $8J_s$
and $88$, respectively. Indeed, the corresponding bounds are
\begin{align*}
 13.8475+1.67+1.35-3.726&=13.1415,\\
 13.8475+2\cdot 1.75-4.044&=13.3035.
\end{align*}
Thus $(T_I+T_{I'})/2\geq(13.14+13.30)/2=13.22$ for a four-entry block
of type $V_8$. In all cases the average is at least $13.2$,
so~\eqref{eqn18} implies~\eqref{eqn13}. \qed

\section{Proof of Theorem~\ref{theo1.4}}

In this section, we complete the proof of Theorem~\ref{theo1.4} by summing the local inequalities.
We then apply it to a conjecture of Gutin and Yeo on $5$-cycles.

\bigskip

\noindent\textbf{Proof of Theorem~\ref{theo1.4}.}
Suppose the theorem fails and take $G$ as in Lemma~\ref{lem2.3}.
Write $W=w(G)$ and use the sign assignments in~\eqref{eqn6}.
Lemmas~\ref{lem5.1} and~\ref{lem7.1} give $P_e\geq13.2w_e$ for every
$e\in E(G)$. Summing over these edges and applying Lemma~\ref{lem3.2}
and~\eqref{eqn10}, we obtain
\begin{align*}
 \mac(G)\geq\frac W2+\frac1{44}\sum_e\Phi_e
 \geq\frac W2+\frac1{44}\sum_e P_e
 \geq\frac W2+\frac{13.2}{44}W=\frac45 W,
\end{align*}
a contradiction. The unweighted $C_5$ has five edges and maximum cut size four. \qed

\bigskip

Every maximum cut of the unweighted $C_5$ misses exactly one edge.
Gutin and Yeo asked whether one can choose a single set of edges with this property
for all $5$-cycles simultaneously.

\begin{conj}{\rm(Gutin and Yeo~\cite{GY23})}\label{conj8.1}
Every triangle-free subcubic graph $G$ has a set $F\subseteq E(G)$ such that
$|F\cap E(C)|=1$ for every $5$-cycle $C$ of $G$.
\end{conj}

As observed by Gutin and Yeo~\cite{GY23}, Theorem~\ref{theo1.4} implies
Conjecture~\ref{conj8.1}. Let $\mathcal C$ be the set of $5$-cycles in $G$.
Assign each edge weight equal to the number of members of $\mathcal C$
containing it. A maximum cut $D$ then satisfies
\begin{align*}
 4|\mathcal C|=\frac45w(G)\leq w(D)
 =\sum_{C\in\mathcal C}|D\cap E(C)|\leq4|\mathcal C|.
\end{align*}
Indeed, every cut meets each $5$-cycle in at most four edges. Equality
forces four on every cycle of $\mathcal C$, so take $F=E(G)\setminus D$.

In fact, a direct argument gives a stronger statement without the triangle-free assumption.

\begin{coro}\label{coro8.2}
In any subcubic graph, the complement of every maximum-cardinality cut is a matching
meeting each $5$-cycle in exactly one edge.
\end{coro}

\pf Let $F$ be the set of edges outside such a cut.
If two edges of $F$ meet at $v$, moving $v$ to the other part adds at least
two edges to the cut and removes at most one, a contradiction. Thus $F$
is a matching, so it meets a $5$-cycle in at most two edges. It meets
the cycle in an odd number of edges by parity, hence in exactly one. \qed

\bigskip

The parity argument used to prove Corollary~\ref{coro8.2} also appears in Shapko et al.~\cite{SYIMS26}.
It applies whenever the edges outside the cut form a matching. Thus a result of
Hao, Luo and M\'a\v{c}ajov\'a~\cite{HLM26} gives a cut in every subcubic graph whose parts
differ in size by at most two and whose complement meets each $5$-cycle exactly once.

\section{Proof of Theorem~\ref{theo1.8}}

In this section, we determine the best possible coefficient of $w(T)$ in the spanning
tree bound. We first show that it is $3/8$ for triangle-free subcubic graphs and then
prove that it drops to $1/4$ when the maximum degree is unrestricted.

For triangle-free subcubic graphs, Gutin and Yeo obtained the following improvement
of Theorem~\ref{theo1.6}.

\begin{theo}{\rm(Gutin and Yeo~\cite{GY23})}\label{theo9.1}
Let $T$ be a spanning tree of a connected triangle-free subcubic graph $G$. Then
\begin{align*}
 \mac(G)\geq\frac{w(G)}2+0.3193w(T).
\end{align*}
\end{theo}

Applying an argument of Gutin and Yeo~\cite{GY23} to Theorem~\ref{theo1.4}, we can
replace $0.3193$ in Theorem~\ref{theo9.1} by $3/8$, confirming Conjecture~\ref{conj1.7}
for subcubic graphs.

\begin{coro}\label{coro9.2}
Let $T$ be a spanning tree of a connected triangle-free subcubic graph $G$. Then
$\mac(G)\geq w(G)/2+3w(T)/8$, with equality for the unweighted $C_5$.
\end{coro}

\pf The bipartition of $T$ gives a cut of weight at least $w(T)$.
Taking a weighted average of the bound in Theorem~\ref{theo1.4} and this bound gives
\begin{align*}
 \mac(G)\geq\frac58\cdot\frac45w(G)+\frac38w(T)=\frac{w(G)}2+\frac{3w(T)}8.
\end{align*}
For the unweighted $C_5$, we have $\mac(G)=4$, $w(G)=5$ and $w(T)=4$.
Hence the coefficient $3/8$ is best possible. \qed

\bigskip

We now show why the degree restriction in Corollary~\ref{coro9.2} is essential.
We attach a subdivided star to a regular triangle-free graph, one leaf at each
old vertex. Putting an old vertex opposite the center costs one of the two edges
on its branch. To control what the cut can gain in return, we need a bound on
the number of old edges it cuts in terms of the number of such vertices.

Let $q=2^m$, where $m\geq3$ is odd, and let $\mathbb F_q$ be the field of order $q$.
Let $H_q$ be the graph with vertex set $\mathbb F_q^2$ in which the neighbors of $v$ are
$v+(a,a^3)$, $a\in\mathbb F_q\setminus\{0\}$.
After interchanging the two coordinates, this is the Kasami graph of de Caen and van Dam~\cite{CD99}
(see also Deng et al.~\cite{DHWX24}).
These $q-1$ steps are distinct and self-inverse, so $H_q$ is a simple
$(q-1)$-regular graph. A triangle would give nonzero $a,b,a+b$ with
$a^3+b^3=(a+b)^3$, contrary to $ab(a+b)\ne0$ in characteristic two.
The following bound comes from counting three-step walks in $H_q$.

\begin{lem}\label{lem9.3}
Let $n=q^2$, $d=q-1$ and $\lambda=1+\sqrt{2q}$. If $S\subseteq V(H_q)$ and $|S|=k$, then
\begin{align*}
 |\delta_{H_q}(S)|\leq (d+\lambda)\frac{k(n-k)}n.
\end{align*}
\end{lem}

\pf In one step we add $(a,a^3)$, allowing $a=0$ so that we may stay at the same vertex.
We first count the three-step walks with a prescribed displacement $(x,y)$.
If the steps use $a,b,c$, put $p=a+b$ and $r=a+c$. Since $a+b+c=x$,
we recover $a=x+p+r$, $b=x+r$ and $c=x+p$ uniquely. The remaining condition is
\begin{align*}
 y+x^3=a^3+b^3+c^3+(a+b+c)^3=pr(p+r).
\end{align*}
For $y=x^3$, the three lines $p=0$, $r=0$, $p=r$ meet only at the origin,
giving $3(q-1)+1=3q-2$ solutions. Otherwise $p,r,p+r$ are all nonzero.
For each $z=r/p\notin\{0,1\}$, the equation
$p^3z(1+z)=y+x^3$ has a unique solution for $p$: cubing permutes $\mathbb F_q$
since $m$ is odd and $\gcd(3,q-1)=1$. Thus there are $q-2$ solutions.

For $0\leq i\leq3$, let $f_i(v)$ be the number of $i$-step walks from $v$
ending in $S$, minus $q^ik/n$, the average over all starting vertices.
Indeed, reversing walks shows that each of the $k$ possible endpoints
has $q^i$ walks ending there. In particular, $f_0$ equals $1-k/n$ on $S$
and $-k/n$ elsewhere. Counting by the first step gives
\begin{align*}
 f_{i+1}(v)=\sum_{a\in\mathbb F_q}f_i(v+(a,a^3))\qquad(0\leq i\leq2).
\end{align*}
There are $q-2$ three-step walks to each vertex and $2q$ extra walks to
each one-step endpoint. Thus $f_3(v)=(q-2)\sum_u f_0(u)+2q f_1(v)=2q f_1(v)$.
For $0\leq i,j\leq2$, reversing one step gives $\sum f_{i+1}f_j=\sum f_if_{j+1}$, with sums over
all vertices. In particular,
\begin{align*}
 \sum f_1^2=\sum f_0f_2,\qquad
 \sum f_2^2=\sum f_1f_3=2q\sum f_1^2.
\end{align*}
By Cauchy--Schwarz inequality, $(\sum f_1^2)^2\leq(\sum f_0^2)(\sum f_2^2)
=2q(\sum f_0^2)(\sum f_1^2)$. Hence $\sum f_1^2\leq2q\sum f_0^2$,
also when $f_1$ vanishes.

For $v\in S$, $q f_0(v)-f_1(v)$ counts its neighbors outside $S$.
Since $f_0+k/n$ is one on $S$ and zero elsewhere, and both $f_0,f_1$
sum to zero, a second application of the Cauchy--Schwarz inequality gives
\begin{align*}
 |\delta_{H_q}(S)|
 &=\sum_{v\in S}(q f_0(v)-f_1(v))=q\sum f_0^2-\sum f_0f_1\\
 &\leq q\sum f_0^2+\sqrt{\textstyle\sum f_0^2\sum f_1^2}
 \leq(q+\sqrt{2q})\frac{k(n-k)}n.
\end{align*}
Here $\sum f_0^2=k(1-k/n)^2+(n-k)(k/n)^2=k(n-k)/n$ and
$q+\sqrt{2q}=d+\lambda$. \qed

\bigskip

We can now prove Theorem~\ref{theo1.8}.

\bigskip

\noindent\textbf{Proof of Theorem~\ref{theo1.8}.}
For $j\geq1$, put
\begin{align*}
 t=2^j,\qquad q=2t^4,\qquad n=q^2,\qquad
 d=q-1,\qquad \lambda=2t^2+1,\qquad x=t\lambda.
\end{align*}
Since $q=2^{4j+1}$, we may take $H_q$ as above and assign each of its edges weight one.
We adapt the subdivided star construction of Gutin and Yeo~\cite{GY23} by changing the edge weights.
Write $V(H_q)=\{v_1,\ldots,v_n\}$, choosing $v_1v_2v_3$ to be a path as in
Figure~\ref{fig6}. Add a new vertex $r$ and, for each $i\in\{1,\ldots,n\}$,
a path $r u_i v_i$ with a new internal vertex $u_i$. Assign each new edge
weight $x$. Denote the resulting graph by $G_j$ and the subgraph formed
by the $2n$ new edges by $T_j$.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[every node/.style={font=\small},dot/.style={circle,fill,inner sep=1.65pt}]
 \node[dot,label=above:$r$] (r) at (0,2.75) {};
 \draw[rounded corners] (-4,-0.65) rectangle (4,0.37);
 \node at (-4.5,-0.1) {$H_q$};
 \foreach \i/\x in {1/-3.35,2/-1.95,3/-0.55,n/3.25}{
   \node[dot,label=right:$u_{\i}$] (u\i) at (\x,1.3) {};
   \node[dot,label=below:$v_{\i}$] (v\i) at (\x,0) {};
   \draw (r)--(u\i)--(v\i);
 }
 \node at (1.3,1.3) {$\cdots$};
 \node at (1.3,0) {$\cdots$};
 \draw[dashed] (v1) to[bend left=10] (v2);
 \draw[dashed] (v2) to[bend left=10] (v3);
 \node at (2,2.24) {$x$};
 \node at (3,0.78) {$x$};
\end{tikzpicture}
\caption{The construction of $G_j$. The solid edges of weight $x$ form $T_j$; and
the dashed edges represent edges of $H_q$, each of weight one.}
\label{fig6}
\end{figure}

The subdivided star $T_j$ spans all $2n+1$ vertices, so $G_j$ is connected
and its order increases with $j$. No triangle is created since $r,v_i$,
the only neighbors of $u_i$, are nonadjacent. Every other spanning tree has
$2n$ edges but uses an edge of weight $1<x$, so $T_j$ is the unique maximum-weight spanning tree.

Fix the side of $r$ in a cut and let $S$ consist of the vertices of $H_q$
on the opposite side. If $v_i\notin S$, placing $u_i$ opposite $r$ cuts both
edges of $r u_i v_i$ and gives weight $2x$. If $v_i\in S$, exactly one of
these two edges is cut, giving weight $x$. The choices for the vertices
$u_i$ are independent. Consequently
\begin{align*}
 \mac(G_j)
 =2xn+\max_{S\subseteq V(H_q)}
       \bigl\{|\delta_{H_q}(S)|-x|S|\bigr\}.
\end{align*}
Put $D=d+\lambda=2t^2(t^2+1)$. Applying Lemma~\ref{lem9.3} with $k=|S|$
and completing the square gives
\begin{align*}
 \mac(G_j)&\leq 2xn+\max_{0\leq k\leq n}\left\{D\frac{k(n-k)}{n}-xk\right\}
  \leq 2xn+\frac{n(D-x)^2}{4D}.
\end{align*}
Now $w(G_j)=dn/2+2xn$, $w(T_j)=2xn$ and
$(D-x)^2/D-d=\lambda-2x+x^2/D$. Combining the upper bound with
Theorem~\ref{theo1.6} for the lower bound gives
\begin{align*}
 \frac14\leq\frac{\mac(G_j)-w(G_j)/2}{w(T_j)}
 \leq\frac14+\frac18\left(\frac{\lambda}{x}+\frac{x}{D}\right)
 <\frac14+\frac1{4t}\leq\frac38.
\end{align*}
The two error terms explain the choice of $x$: it must be large compared with
$\lambda$ but small compared with $D$. Indeed, for $x=t\lambda$ we have
$\lambda/x=1/t$ and $x/D=(2t^2+1)/(2t(t^2+1))<1/t$.
Thus every $G_j$ violates Conjecture~\ref{conj1.7}, and the ratio tends to
$1/4$ as $j$ tends to infinity.
Together with Theorem~\ref{theo1.6}, this proves that $\theta=1/4$. \qed

\bigskip
\bigskip

{\bf Acknowledgements.}
This work was supported by the National Natural Science Foundation of China (No. 12171239).

\section*{Declaration of generative AI use}
\noindent During the preparation of this work, the author used ChatGPT to discuss proof strategies,
check proofs, and improve the language and readability of the manuscript.
The author takes full responsibility for the accuracy and integrity of the work.


\begin{thebibliography}{99}
\addcontentsline{toc}{section}{\refname}
\addtolength{\baselineskip}{-1ex}

\bibitem{BL86}
J.A. Bondy and S.C. Locke, Largest bipartite subgraphs in triangle-free graphs with maximum degree three,
{\it J. Graph Theory} {\bf 10} (1986) 477--504.

\bibitem{CD99}
D. de Caen and E.R. van Dam, Association schemes related to Kasami codes and Kerdock sets,
{\it Des. Codes Cryptogr.} {\bf 18} (1999) 89--102.

\bibitem{DHWX24}
H. Deng, H. Huang, G. Weng and Q. Xiang,
The BCH family of storage codes on triangle-free graphs and its relation to $R(3,t)$,
{\it IEEE Trans. Inform. Theory} {\bf 70} (2024) 6258--6268.

\bibitem{DLP25}
Z. Dvo\v{r}\'ak, B. Lidick\'y and L. Postle, $11/4$-colorability of subcubic triangle-free graphs,
{\it Adv. Comb.} (2025) Paper No.~5, 61 pp.

\bibitem{DSV14}
Z. Dvo\v{r}\'ak, J.-S. Sereni and J. Volec,
Subcubic triangle-free graphs have fractional chromatic number at most $14/5$,
{\it J. Lond. Math. Soc.} {\bf 89} (2014) 641--662.

\bibitem{GGYZ24}
S. Gerke, G. Gutin, A. Yeo and Y. Zhou, Lower bounds for maximum weight bisections of graphs with bounded degrees,
arXiv: 2401.10074, 2024.

\bibitem{GGYZ26a}
S. Gerke, G. Gutin, A. Yeo and Y. Zhou,
Lower bounds for maximum weight bisections of weighted triangle-free subcubic graphs,
{\it J. Graph Theory} {\bf 113} (2026) 252--273.

\bibitem{GGYZ26b}
S. Gerke, G. Gutin, A. Yeo and Y. Zhou, Sharp lower bounds for weighted bisections of graphs with bounded maximum degree,
arXiv: 2611.22760, 2026.

\bibitem{GY23}
G. Gutin and A. Yeo, Lower bounds for maximum weighted cut,
{\it SIAM J. Discrete Math.} {\bf 37} (2023) 1142--1161.

\bibitem{HLM26}
R.-X. Hao, Y. Luo and E. M\'a\v{c}ajov\'a, $2$-quasi-bisections of subcubic graphs,
arXiv: 2612.10042, 2026.

\bibitem{Ha26a}
W. Hausmann, An asymptotic bound for weighted bisections in triangle-free subcubic graphs,
arXiv: 2612.30394, 2026.

\bibitem{Ha26b}
W. Hausmann, Weighted Max Cut in subcubic graphs,
arXiv: 2611.05178, 2026.

\bibitem{HS82}
G. Hopkins and W. Staton, Extremal bipartite subgraphs of cubic triangle-free graphs,
{\it J. Graph Theory} {\bf 6} (1982) 115--121.

\bibitem{PT86}
S. Poljak and D. Turz\'{\i}k, A polynomial time heuristic for certain subgraph optimization problems
with guaranteed worst case bound, {\it Discrete Math.} {\bf 58} (1986) 99--104.

\bibitem{SYIMS26}
D. Shapko, E. Yurov, D. Iarochkin, A. Mamleev and A. Solganik,
Regular graphs without internal partitions or external bisections,
arXiv: 2612.27709, 2026.

\bibitem{WZ26}
S. Wu and Q. Zeng, Weighted bisections of triangle-free subcubic graphs, arXiv: 2611.19881, 2026.

\bibitem{XY08}
B. Xu and X. Yu, Triangle-free subcubic graphs with minimum bipartite density,
{\it J. Combin. Theory Ser. B} {\bf 98} (2008) 516--537.

\bibitem{Zh09}
X. Zhu, Bipartite subgraphs of triangle-free subcubic graphs,
{\it J. Combin. Theory Ser. B} {\bf 99} (2009) 62--83.

\end{thebibliography}
\end{document}